\documentclass[11pt]{amsart}
\usepackage[T1,OT1]{fontenc}

\usepackage[a4paper,top=3cm,bottom=3cm,left=2.5cm,right=2.5cm]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs,array,xcolor}
\usepackage{microtype}
\usepackage[unicode,colorlinks=true,citecolor=red,linkcolor=blue,urlcolor=blue,bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}

\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\newcommand{\C}{\mathbb C}
\newcommand{\g}{\mathfrak g}
\newcommand{\h}{\mathfrak h}
\newcommand{\tlie}{\mathfrak t}
\newcommand{\slie}{\mathfrak s}
\newcommand{\OO}{\mathcal O}
\newcommand{\scrK}{\mathcal K}
\newcommand{\der}{ \mathrm{der} }
\newcommand{\ad}{ \operatorname{ad} }
\newcommand{\Ad}{ \operatorname{Ad} }
\newcommand{\Lie}{ \operatorname{Lie} }
\newcommand{\Spec}{ \operatorname{Spec} }
\newcommand{\Sym}{ \operatorname{Sym} }
\newcommand{\Tor}{ \operatorname{Tor} }
\newcommand{\HH}{\mathrm H}

\newcommand{\CT}{ \operatorname{CT} }

\newcommand{\id}{ \mathrm{id} }
\newcommand{\minorhead}[1]{\par\smallskip\noindent\textbf{#1}\enspace\ignorespaces}

 \allowdisplaybreaks[2] 
\numberwithin{equation}{section}

\hypersetup{pdftitle={Derived Harish-Chandra restriction and Koszul homology of commuting pairs},pdfauthor={Mingfang Ji, Tao Xie, Wei Yang}}
\title[Derived Harish-Chandra restriction]{Derived Harish-Chandra restriction and Koszul homology of commuting pairs}
\author{Mingfang Ji}
\address{College of Computer Science and Artificial Intelligence, Fudan University, Shanghai, China}
\address{Beijing Tongming Lake Information Technology Application Innovation Center, Beijing, China}
\address{Institute of Systems for Advanced Computing, Fudan University, Shanghai, China}
\email{26113050055@m.fudan.edu.cn}

\author{Tao Xie}
\address{Key Laboratory of High Confidence Software Technologies (Peking University), Ministry of Education, China}
\address{School of Computer Science, Peking University, Beijing, China}
\address{College of Computer Science and Artificial Intelligence, Fudan University, Shanghai, China}
\address{Institute of Systems for Advanced Computing, Fudan University, China}
\address{Shanghai Institute of Systems for Open Computing, China}
\address{School of Computer Science and Engineering, Southeast University, Nanjing, China}
\email{taoxie@pku.edu.cn}

\author{Wei Yang}
\address{College of Computer Science and Artificial Intelligence, Fudan University, Shanghai, China}
\address{Beijing Tongming Lake Information Technology Application Innovation Center, Beijing, China}
\address{Institute of Systems for Advanced Computing, Fudan University, Shanghai, China}
\email{yang{\fontencoding{T1}\selectfont\textunderscore}wei@fudan.edu.cn}

\thanks{The authors are listed in alphabetical order.}
\thanks{Mingfang~Ji is affiliated with College of Computer Science and Artificial Intelligence, Fudan University, Shanghai, China; Beijing Tongming Lake Information Technology Application Innovation Center, Beijing, China; and Institute of Systems for Advanced Computing, Fudan University, Shanghai, China. Tao~Xie is affiliated with Key Laboratory of High Confidence Software Technologies (Peking University), Ministry of Education, China; School of Computer Science, Peking University, Beijing, China; College of Computer Science and Artificial Intelligence, Fudan University, Shanghai, China; Institute of Systems for Advanced Computing, Fudan University, China; Shanghai Institute of Systems for Open Computing, China; and School of Computer Science and Engineering, Southeast University, China. Wei~Yang is affiliated with College of Computer Science and Artificial Intelligence, Fudan University, Shanghai, China; Beijing Tongming Lake Information Technology Application Innovation Center, Beijing, China; and Institute of Systems for Advanced Computing, Fudan University, Shanghai, China.}
\date{January 3, 2027}
\begin{document}

\begin{abstract}
Let $\g$ be a finite-dimensional reductive Lie algebra over a field of characteristic zero. We prove the derived Harish-Chandra conjecture of Berest, Felder, Patotski, Ramadoss and Willwacher for the two-dimensional abelian Lie algebra. Restriction to a Cartan subalgebra induces an isomorphism on invariant Koszul homology in every degree. We construct the inverse by integration over the flag variety and compute its normalization at a regular semisimple element. The resulting trace formula gives a two-variable constant term identity and admits a componentwise analogue for group commutators. Before taking invariants, we use Ginzburg's vanishing theorem to identify the homology algebra in terms of the normalized isospectral commuting variety. We deduce that ordinary and symbolic powers of the commutation ideal coincide.
\end{abstract}

\maketitle
\tableofcontents\clearpage
\section{Introduction}\label{sec:main}
Fix a field $k$ of characteristic zero, a finite-dimensional reductive Lie algebra $\g$ over $k$, a Cartan subalgebra $\h$ and its Weyl group $W$. The equations $[X,Y]=0$ cut out the commuting scheme in $\g^2$. Their Koszul complex records both functions on the scheme and relations among the equations. Berest, Felder, Patotski, Ramadoss and Willwacher \cite[Conjecture 8.1 and Proposition 8.2]{BF} ask whether simultaneous conjugation invariants in this complex can be computed entirely on $\h^2$. We prove that the restriction map
\[
 \left(k[\g^2]\otimes\bigwedge\nolimits^\bullet\g^*,d\xi=\xi([X,Y])\right)^G\longrightarrow\left(k[\h^2]\otimes\bigwedge\nolimits^\bullet\h^*,0\right)^W
\]
is a quasi-isomorphism. The restriction acts on the exterior generators as well as on both polynomial variables. This proves the matrix case \cite[Conjecture 4.6]{BF} and yields the two-variable constant term identity of \cite[Conjecture 8.5]{BF}.
\minorhead{Constructing the inverse.} Over $\C$, add a flag whose stabilizer Lie algebra contains both inputs. Pullback to this incidence variety gives a map $r$. The perfect pairing on exterior powers and integration over the flag variety give a map $h$ in the opposite direction. For regular semisimple $x$, exactly $|W|$ flags have stabilizer Lie algebra containing $x$. On each branch the second input must lie in that same Lie algebra. At each flag the determinant from the normal part of the commutation equations cancels the denominator in the integral. A grading and compatibility with multiplication extend the calculation to the full space.

On invariant cohomology the maps satisfy
\[
 \begin{gathered}
 \HH^\bullet(K_{\g})^G
 \ \underset{h}{\overset{r}{\rightleftarrows}}\
 \C[\h^2]\otimes\bigwedge^\bullet\h^*,\\
 hr=|W|\,\id,\qquad rh=\sum_{w\in W} w .
 \end{gathered}
\]
Exterior degree $i$ corresponds to cohomological degree $-i$. On the $W$-invariants on the right, $|W|^{-1}h$ is the inverse of restriction.

\minorhead{Related work.} Ginzburg \cite[Section 3.4 and Theorem 4.5.2]{Gin} uses the same incidence variety with the bracket valued in the nilpotent radical. Taking values in the full Borel subalgebra retains the odd variables from its Cartan quotient. Hemelsoet, Lachowska and Qi \cite[Theorem 3.1]{HLQb} construct a transfer for this larger complex in a parabolic setting. For $P=G$ they prove the first composite identity and state the second on degree-zero cohomology. Their proof already contains the ingredients for extending the projector to higher degrees. We explain the connection in Section~\ref{sec:allhom}. Our proof of restriction computes the local trace on exterior generators directly, without using the vanishing theorem.
\par Li, Nadler and Yun \cite[Corollary 6.3.5 and Theorem 6.4.1]{LNY} compute derived functions on the group commuting stack and prove restriction for invariant functions on the classical Lie algebra commuting scheme. They state these results under Ansatz~1.4.2. Dhillon and Taylor \cite[Theorem 1.1 and p.~5]{DT} subsequently proved the monoidal equivalence used in that calculation. Sections~\ref{sec:groupproof} and~\ref{sec:gtrace} use the trace to compute restriction on each component of the derived group commuting scheme. Our Lie algebra proof uses neither the group calculation nor prior reducedness of the commuting scheme.
\subsection*{Formal verification}The Lean~4 development \cite{HC} uses Mathlib \cite{TMC}. Its main theorem identifies the natural chain map over the given field and proves that it is a quasi-isomorphism. Appendix~\ref{app:lean} lists the formal statements and explains how to check their dependencies.
\subsection*{The conjecture and the natural chain map}
As in \cite[Section 8.1, pp.~2866--2867]{BF} let $\mathfrak a$ be the two-dimensional abelian Lie algebra. The scheme of its representations in $\g$ is cut out by $[X,Y]=0$. For the invariants we may take $G$ to be the adjoint group of $[\g,\g]$, acting trivially on the center of $\g$. Any connected reductive group inducing the same adjoint action gives the same invariants. Introduce the homologically graded commutative differential graded algebra
\[
 K_{\g}=\left(k[\g^2]\otimes\bigwedge\nolimits^\bullet\g^*,d\right),
 \qquad d|_{k[\g^2]}=0,\qquad d\xi(X,Y)=\xi([X,Y]).
\]
Here $\xi\in\g^*$ has homological degree one and the differential extends by the graded Leibniz rule. Restrict both inputs of functions to $\h$ and the degree-one exterior generators by $\g^*\to\h^*$. This gives the natural chain map
\begin{equation}\label{eq:LieRes}
 \Phi_{\g}:K_{\g}^G\longrightarrow
              (k[\h^2]\otimes\bigwedge\nolimits^\bullet\h^*)^W .
\end{equation}
The target has zero differential. Group invariants always refer to the algebraic action. For nonsplit forms use the geometric Weyl group with its descent data as in Section~\ref{sec:lie}.

\begin{thm}\label{thm:LieRes}
The map \eqref{eq:LieRes} induces an isomorphism in every homological degree. No reducedness hypothesis on the affine quotient of the commuting scheme is required.
\end{thm}
By \cite[Proposition 8.2]{BF}, this proves Conjecture~8.1 there without the reducedness proviso. Chevalley restriction in degree zero and agreement of Euler characteristics alone would each be insufficient. In particular, for $M_i=\HH_i(K_\g^G)$ we obtain $M_i=0$ whenever $i>\dim\h$. Over $\C$, Charbonnel \cite{Char05} proved the rank bound even before taking invariants. We begin over $k=\C$.

\section{Restriction by integration on the flag variety}\label{sec:trace}

\begin{thm}\label{thm:traceLie}
Let $G$ be a connected complex reductive algebraic group with $\g=\Lie G$, maximal torus $T\subset G$, $\h=\Lie T$ and $W=N_G(T)/T$. The chain map restricting both inputs and the exterior variables to $\h$,
\[
 \Phi_{\g}:K_{\g}^G\longrightarrow
 \bigl(\C[\h^2]\otimes\textstyle\bigwedge^\bullet\h^*\bigr)^W
\]
induces an isomorphism in every homological degree.
\end{thm}

We add a Borel subalgebra containing both inputs. Pullback along the map forgetting this choice has a transpose defined by the exterior pairing and integration over the flag variety. Fixing a regular semisimple first input $x$ gives $|W|$ Borel subalgebras containing $x$. We compute the contribution of each one with the second input varying in that subalgebra. A multiplication identity on the entire complex controls injectivity elsewhere.

Write homological degree $i$ as cohomological degree $-i$, so for an ordinary module $L$ the complex $L[m]$ places it in degree $-m$. Let $K(V,s)$ be the Koszul complex for a section $s$ of a vector bundle $V$, with $\bigwedge^i V^*$ in degree $-i$ and differential contraction with $s$. The top projection below is the chain map to $\det V^*[\operatorname{rank} V]$.

\subsection{Adding a flag}

Take a Borel subgroup $B=T\ltimes U$ with unipotent radical $U$ and $\mathfrak b=\Lie B$. On $F=G/B$ consider the exact sequence
\[
 0\longrightarrow E=G\times^B\mathfrak b
 \longrightarrow \g\otimes\OO_F\longrightarrow Q\longrightarrow0 .
\]
The fiber $E_p$ is the Lie algebra of the stabilizer of $p$. The infinitesimal action identifies $Q=T_F$. Set
\[
 d=\dim\g,\qquad b=\dim\mathfrak b,\qquad n=\dim F=d-b,
 \qquad \omega_F=\det Q^* .
\]
Put $Y=\g^2$, $R=\C[Y]$ and let $X$ be the total space of $E\oplus E$. Forgetting the flag gives a projective map $f:X\to Y$, since $X\hookrightarrow F\times Y$ is a closed immersion and $F$ is projective. Use the same symbols for pulled-back bundles. The two sections
\[
 s_x(p,x,y)=x\bmod E_p,\qquad s_y(p,x,y)=y\bmod E_p
\]
on $F\times Y$ have common zero scheme $X$. After local splitting of the exact sequence their components are independent sets of fiber coordinates, so $K(Q,s_x)\otimes K(Q,s_y)$ resolves $\OO_X$.

Put $A=K_\g$. On $X$ use the bracket section $[x,y]$ of $E$ and set
\[
 \mathcal D=K(E,[x,y]),\qquad D=\mathrm R\Gamma(X,\mathcal D).
\]
As $E_p$ is a subalgebra, the bracket indeed lies in $E$. Restriction of coefficients and exterior generators gives
\[
 r:A\longrightarrow D .
\]
Here $D$ is an object of the derived category of $R$-modules, equipped with an $A$-action, and $r(a)=a\cdot1$. Concretely, pull a finite affine cover of $F$ back to $X$ and use the total \v{C}ech complex. The algebra $A$ acts on sections on each intersection. For Koszul resolutions of regular sequences and \v{C}ech calculations on affine covers see \cite[Tags 062D and 01X8]{Stacks}.

\begin{lem}\label{lem:traceB}
Restriction at the flag $B\in F$ of inputs and exterior generators to $\h$ induces an isomorphism
\[
 \HH^{-i}(D)^G \xrightarrow{\ \sim\ }
 \C[\h^2]\otimes\textstyle\bigwedge^i\h^* .
\]
Its composite with $\HH^{-i}(r)$ is ordinary restriction.
\end{lem}
\begin{proof}
In the last assertion the source of $\HH^{-i}(r)$ is restricted to $\HH^{-i}(A)^G$. Push forward by the affine map $X\to F$. Each term is the homogeneous sheaf associated to the rational $B$-module
\[
 M=\C[\mathfrak b^2]\otimes\textstyle\bigwedge^i\mathfrak b^*
\]
We first compute the $G$-invariants of its sheaf cohomology.

Identify $B/T$ with $U$ with left $B$-action sending $u$ to $u_0tut^{-1}$ under $u_0t$. Resolve $M$ by homogeneous cochains with term $\C[U^{j+1}]\otimes M$ in degree $j$, diagonal action and differential the alternating sum of pullbacks by omissions. Augment by constant functions. Insertion of the identity in the first position contracts the augmented complex of vector spaces. Each term is coinduced from the $T$-module $V=\C[U^j]\otimes M$. Indeed translate the first point to the identity and translate the other points and the value accordingly, leaving stabilizer $T$. Equivalently this term consists of regular functions $a:B\to V$ satisfying $a(bt)=t^{-1}a(b)$. The right $T$-invariant projection realizes it as a $B$-equivariant summand of $\C[B]\otimes V$ with $B$ acting by left translation on $\C[B]$ alone.

Passage to associated sheaves on $F$ preserves exactness since $G\to F$ is trivial on translates of the big cell. The sheaf associated to $\C[B]$ is $(G\to F)_*\OO_G$, acyclic in positive degrees because the map and $G$ are affine. Arbitrary direct sums have the same property by a finite affine cover. Thus global sections of this resolution compute sheaf cohomology. The sections are rational $G$-modules and taking $G$-invariants is exact. Invariant sections are determined by their $B$-invariant value at the base point, giving term $(\C[U^j]\otimes M)^T$ in degree $j$.

Choose an integral cocharacter strictly positive on the positive roots for $B$. The exponential isomorphism $\Lie U\simeq U$ is $T$-equivariant, so every nonconstant monomial in $\C[U]$ has strictly negative weight. All weights of $\mathfrak b^*$ are nonpositive and its zero weight space is $(\mathfrak b/\Lie U)^*=\h^*$. Thus the term in degree $j$ is precisely $\C[\h^2]\otimes\bigwedge^i\h^*$. These elements are pulled back along $\mathfrak b\to\mathfrak b/\Lie U$ and already $B$-fixed. The differential is the alternating differential on constant cochains and the positive cohomology vanishes. Apply this calculation termwise to the bounded complex $\mathcal D$. The bracket vanishes in $\mathfrak b/\Lie U$, so the remaining differential is zero. Each invariant class has a global cycle representative given by the indicated pullback, restricting to the original element.
\end{proof}

\subsection{A local integration formula}

To compare signs at different flags we normalize integration. Let $I:\HH^n(F,\omega_F)\to\C$ be integration of a Dolbeault representative multiplied by a fixed constant. For comparison of algebraic and analytic coherent cohomology see \cite[Section 12, Theorem 1]{Serre}. Termwise comparison and a finite filtration give comparison for bounded complexes of vector bundles. Integration is invariant under holomorphic automorphisms, hence under $G$. Also write $I:\mathrm R\Gamma(F,\omega_F[n])\to\C$, first projecting to degree-zero cohomology since there is no higher cohomology in this shifted complex.

\begin{lem}\label{lem:traceResidue}
Let $s$ be a section of $Q=T_F$ with finite zero set $Z$ consisting of simple zeros. Consider top projection followed by integration,
\[
 \C[Z]\simeq\HH^0\mathrm R\Gamma(F,K(Q,s))
 \longrightarrow\HH^n(F,\omega_F)\xrightarrow{I}\C .
\]
One may choose the normalization of $I$ once so that for every such $s$ this composite is
\[
 a\longmapsto\sum_{p\in Z}\frac{a(p)}{\det((ds)_p:T_pF\to Q_p)} .
\]
\end{lem}
\begin{proof}
Compute on the indicator of one point. Choose a local holomorphic frame $e_j$ for $Q$, writing $s=\sum_j u_j e_j$. Near a simple zero $p$ the $u_1,\ldots,u_n$ are coordinates. On a small polydisk centered there take smooth cutoffs $\chi_j$ depending only on $u_j$, equal to one near zero and zero near the boundary of the $j$th disk. Let $\eta_j=e_j^*$ be the exterior generator in degree $-1$. Use total differential $d_K+(-1)^{\deg_K}\bar\partial$ on the Dolbeault resolution of the Koszul complex. With graded tensor multiplication a total degree-zero cycle is
\[
 \prod_{j=1}^n
 \left(\chi_j-\eta_j\frac{\bar\partial\chi_j}{u_j}\right).
\]
Each factor is closed since $d_K\eta_j=u_j$, with the quotient set to zero near zero. The product has support inside the polydisk and extends by zero. Under augmentation it represents the indicator.

The top component contains $\eta_1\wedge\cdots\wedge\eta_n$. Write this as $J(u)\,du_1\wedge\cdots\wedge du_n$. Then $J(0)=\det((ds)_p)^{-1}$. For holomorphic $h$, Stokes' theorem and Cauchy's formula give
\[
 \int \frac{\bar\partial\chi_j}{u_j}\wedge h(u_j)\,du_j
       =-2\pi\sqrt{-1}\,h(0).
\]
Integrating successively yields $J(0)$ times a nonzero constant depending only on $n$ and the ordering of forms. Divide $I$ by this constant. For $n=0$ integration is evaluation at a point.
\end{proof}

\subsection{Constructing the reverse map globally}

Set $L=\det\g^*\otimes R$. With top projection $\tau_A:A\to L[d]$, exterior multiplication gives the perfect pairing
\[
 (a,a')\longmapsto\tau_A(aa'),\qquad
 A\xrightarrow{\ \sim\ }\mathrm R\operatorname{Hom}_R(A,L[d]).
\]
The pairings of free modules in each complementary degree are perfect and the Leibniz rule gives compatibility with the differential. We construct $\tau_D:D\to L[d]$ on ordinary schemes.

First project $\mathcal D$ onto $\det E^*[b]$, then take global sections using the Koszul resolution of $X$. This gives a map to the first line of
\begin{align*}
 &\mathrm R\Gamma\bigl(F\times Y,\,
 K(Q,s_x)\otimes K(Q,s_y)\otimes\det E^*[b]\bigr)\\
 &\quad\longrightarrow
 \mathrm R\Gamma\bigl(F\times Y,\, K(Q,s_x)\otimes\det\g^*[d]\bigr)\\
 &\quad\longrightarrow
 \mathrm R\Gamma(F,\omega_F[n])\otimes L[d]
 \xrightarrow{\ I\otimes1\ }L[d].
\end{align*}
The first arrow takes the top Koszul term for $s_y$, the second for $s_x$. Use $\det E^*\otimes\det Q^*=\det\g^*$ and $b+n=d$. To fix shift signs, the first arrow sends the top term $\det Q^*\otimes\det E^*$ directly to $\det\g^*$ with the determinant order $Q^*$ before $E^*$ from $0\to Q^*\to\g^*\to E^*\to0$. The two lines occur in the same degree $-d$, so this convention defines a chain map.

All maps are $G$-equivariant.

Use the perfect pairing on $A$ to define $h:D\to A$ as the adjoint of
\[
 A\otimes_R^{\mathbf L}D\longrightarrow L[d],\qquad
             (a,z)\longmapsto\tau_D(a\cdot z)
\]
with the convention $\tau_A(a\,h(z))=\tau_D(a\cdot z)$. These are equalities of morphisms in the derived category. Put $c=h(1_D)\in\HH^0(A)$. Then
\begin{equation}\label{eq:traceProduct}
 h r=c\cdot\id_A .
\end{equation}
Indeed pairing both sides gives $\tau_D(r(aa'))$ and $\tau_A(aa'c)$, equal by taking $z=1_D$.
Give the coordinates of $x,y$ weight one, the exterior generators for the bracket weight two and those for $s_x,s_y$ weight one. Give both target lines of $\tau_A$ and $\tau_D$ weight $2d$, the total in the latter case being $2b+2n=2d$. All constructions preserve weights. Hence $c$ has weight zero and is constant, even in the possible presence of nilpotents in $\HH^0(A)$.

\subsection{The calculation at a regular semisimple input}

Fix regular semisimple $x\in\h$. Let $S=\C[\g]$ be the coordinate ring of the second input $y$. Subscript $x$ means derived tensor product along $R\to S$. The zeros of $s_x$ on $F$ are the Borel subalgebras containing $x$, precisely $p_w=\dot wB$ for $w\in W$. Indeed a semisimple element in a Borel subalgebra lies in one of its Cartan subalgebras, and the only Cartan containing regular semisimple $x$ is $\h$. At such a zero $p$, move the flag along $\exp(tZ)p$ and transport the fiber back by $\exp(-tZ)$ to get
\begin{equation}\label{eq:traceJac}
 (ds_x)_p(Z\bmod E_p)=[x,Z]\bmod E_p,\qquad
 J_p=\det(\ad_x|_{Q_p})\ne0 .
\end{equation}
Nonvanishing follows from the root space decomposition of $Q_p$. The first section therefore still defines a regular sequence. At each zero the second section consists of independent linear coordinates of $y$, also a regular sequence.

Thus we can specialize directly on complexes. More precisely, the Koszul resolution of $X$ tensored with any vector bundle from $F$ gives termwise $R$-flat modules on a finite affine cover of $F$. After specialization they still resolve the ordinary restricted sheaves since the two sets of sections remain regular sequences. This holds for each term of $\mathcal D$, hence by boundedness for the entire complex. The comparison is natural, given on affines by the map from derived to ordinary tensor product. We may therefore specialize $r$, the $A$-action and the top projections together. Integration only requires tensoring complex vector spaces. Transposition under the perfect pairing also commutes with extension of scalars since $A$ is bounded and termwise finite free.

Consequently
\[
 A_x=K(\g,[x,y])\quad\text{on $\g_y$},\qquad
 D_x\simeq\bigoplus_{p}D_p,\quad
 D_p=K(E_p,[x,y])\quad\text{on $(E_p)_y$}.
\]
Regard $D_p$ as an $S$-complex. The component $r_p:A_x\to D_p$ of $r_x$ is restriction. Let $\tau_p:D_p\to (L\otimes_R S)[d]$ be top projection to $\det E_p^*[b]$ followed by resolving $\OO_{(E_p)_y}$ with $K(Q_p,y\bmod E_p)$ and projecting to its top term. In the definition of $\tau_D$ the $s_y$ projection comes first. Under the augmentation of $K(Q,s_x)$ identifying the direct sum over zeros, the first arrow at each zero is precisely the second step in $\tau_p$. Lemma~\ref{lem:traceResidue} computes the remaining top projection for $s_x$ followed by integration. Thus
\begin{equation}\label{eq:traceSum}
 (\tau_D)_x((z_p)_p)=\sum_p J_p^{-1}\tau_p(z_p).
\end{equation}

\begin{lem}\label{lem:traceBranch}
Each $r_p$ is a quasi-isomorphism and in the derived category of $S$-modules
\[
 \tau_p r_p= J_p\,(\tau_A)_x .
\]
\end{lem}
\begin{proof}
Choose an $\ad_x$-stable splitting $\g=Q_p\oplus E_p$ using the root spaces outside $E_p$ to lift $Q_p$. Write $y=y_Q+y_E$. Then
\[
 A_x=K(Q_p,\ad_x y_Q)\otimes K(E_p,[x,y_E])
\]
is a tensor product on $\g_y$. Send exterior generators $\xi$ of the first factor to $\xi\circ\ad_x$, defining a chain isomorphism from that factor to $K(Q_p,y_Q)$. Its augmentation gives $r_p$, proving the quasi-isomorphism. For $\tau_p r_p$ first make this replacement, then project to the top degree of the second factor and finally to that of the first. Indeed top projection on the second factor commutes with augmentation of the first and thus gives the required lift to the resolution computing $\tau_p$. In both top degrees the chain isomorphism multiplies by $\det(\ad_x|_{Q_p})=J_p$, with $Q_p^*$ preceding $E_p^*$ in both exterior powers. This proves the equality independently of the invariant complement.
\end{proof}

Substitution in \eqref{eq:traceSum} and the perfect pairing give
\begin{equation}\label{eq:traceInverse}
 h_x((z_p)_p)=\sum_p r_p^{-1}(z_p),\qquad h_x r_x=|W|\,\id_{A_x}.
\end{equation}
Indeed when pairing the $p$th term with $a\in A_x$ first write $z_p=r_p(a')$. Then $J_p^{-1}\tau_p(r_p(aa'))=(\tau_A)_x(aa')$. This compares derived morphisms after precomposition with the isomorphism $r_p$. Since $\HH^0(A_x)$ has nonzero unit, the constant $c$ of \eqref{eq:traceProduct} must be $|W|$. Thus $r$ has left inverse $|W|^{-1}h$ on the entire space, without having to deduce torsion-freeness of source homology from its regular semisimple locus.

\subsection{Identification with the natural restriction map}

Lemma~\ref{lem:traceB} and $hr=|W|\id_A$ give injectivity of $\HH^{-i}(\Phi_\g)$. Here $\HH^{-i}(A^G)=\HH^{-i}(A)^G$ by linear reductivity in characteristic zero. To prove surjectivity take $u\in(\C[\h^2]\otimes\bigwedge^i\h^*)^W$. By the lemma lift it to $z\in\HH^{-i}(D)^G$. Put
\[
 v=|W|^{-1}\HH^{-i}(h)(z)\in\HH^{-i}(A)^G .
\]
To compute its restriction fix regular semisimple $x\in\h$ again. We use the natural map from cohomology to cohomology of the specialized complex, with no assumption that taking fibers commutes with cohomology. Restriction of $y$ and the exterior variables of $A_x$ to $\h$ factors through each $r_p$ since $\h\subset E_p$. Thus \eqref{eq:traceInverse} expresses the value of $v$ on $\h$ as the average of the restrictions of the $z_p$.

By the global cycle representative of Lemma~\ref{lem:traceB}, the value at $p_w$ is $(w\cdot u)(x,-)$, where $w$ acts simultaneously on both inputs and on the exterior variables. Indeed transporting the flag back to $B$ by $\dot w^{-1}$ and projecting $\mathfrak b\to\mathfrak b/\Lie U$ induces $w^{-1}$ on $\h$, independent of the representative. This calculation for arbitrary $u$ gives $rh=\sum_{w\in W}w$ under the lemma's identification. For invariant $u$ every summand in the average is $u(x,-)$. The equality holds for every regular semisimple $x\in\h$. The target is an exterior algebra with polynomial coefficients, so equality on this dense open set gives equality everywhere. Hence $\HH^{-i}(\Phi_\g)(v)=u$, proving Theorem~\ref{thm:traceLie}.\hfill$\square$

\section{The base field and matrix algebras}\label{sec:lie}
\subsection{Arbitrary fields of characteristic zero}
Extension of the base field commutes with homology, exterior algebras and both kinds of invariants. For an affine algebraic group invariants are the kernel of the difference of the given coaction and the trivial one. Flat extension preserves this kernel. The same applies termwise to a finite Weyl group. In \cite[Section 7]{BF} invariance can also be defined using the adjoint Lie algebra action. For a nonsplit form $W$ denotes the finite \'etale group scheme $N_G(\h)/Z_G(\h)$ and invariants under $W(k)$ alone need not suffice. First extend faithfully flatly to an algebraic closure, where we choose a maximal torus and identify Cartan subalgebras by conjugation. It remains to treat split root data.

A split semisimple Lie algebra, its standard Cartan, Weyl group and bracket admit a rational model by a Chevalley basis. The center is a trivial direct summand with zero Koszul differential. For the rational model, extension of \eqref{eq:LieRes} to $\C$ is a quasi-isomorphism by the preceding section. By faithful flatness of $\C/\mathbb Q$ it is a quasi-isomorphism over $\mathbb Q$. Extend to an arbitrary algebraically closed field of characteristic zero and descend to obtain Theorem~\ref{thm:LieRes}. No embedding of the given field into $\C$ is needed.\hfill$\square$

\subsection{The matrix conjecture}
For $\g=\mathfrak{gl}_n$ use the trace pairing to identify the dual. Write $X,Y$ for generic matrices and $\Theta$ for the odd matrix. Then $d\Theta=XY-YX$, $G=\mathrm{GL}_n$ and $W=\mathfrak S_n$. Let $x_i,y_i,\theta_i$ be the diagonal coordinates. Quotienting out off-diagonal coordinates and restricting to invariants gives precisely the map in \cite[(4.19)]{BF}. Thus
\[
 \HH_\bullet(k[x,y],n)^{\mathrm{GL}_n}
   \simeq
 \left(k[x_1,\ldots,x_n,y_1,\ldots,y_n]
       \otimes\bigwedge(\theta_1,\ldots,\theta_n)\right)^{\mathfrak S_n}.
\]
On the left we use the notation for representation homology in \cite{BF}. Their Theorem 4.7 treats $n=2$ and Theorem 4.10 includes surjectivity and stabilization statements. D'Alesio \cite[(5.15)]{DA} formulates the diagonal map in the setting of derived Poisson reduction. The argument above works for every finite $n$. For the obstruction to extending the assertion to three or more commuting indeterminates see \cite[Section 4.4.3]{BF}.

\section{A two-variable constant term identity}\label{sec:ct}
Let $\Phi$ be the full root system of the complex reductive Lie algebra $\g$ and put $\ell=\dim\h$, including the center. Write $\CT$ for the coefficient of weight zero in the group algebra of the root lattice. The variables $q,t$ are formal and all denominators are expanded at $(q,t)=(0,0)$. For $\mathfrak{gl}_n$ the identity below is already known for all $n$ by \cite[Theorem 5.5]{BF}. The trace formula gives a uniform derivation for every reduced crystallographic root system.

\begin{cor}[Conjecture 8.5 of \cite{BF}]\label{cor:constant}
We have
\begin{equation}\label{eq:ct}
 \left(\frac{1-qt}{(1-q)(1-t)}\right)^\ell
 \CT\prod_{\alpha\in\Phi}
 \frac{(1-qt e^\alpha)(1-e^\alpha)}
 {(1-q e^\alpha)(1-t e^\alpha)}
 =
 \sum_{w\in W}
 \frac{\det(1-qt w)}
      {\det(1-q w)\det(1-t w)} .
\end{equation}
The determinants on the right are taken on $\h$.
\end{cor}
\begin{proof}
Use the weights of \cite[Section 8.2, Corollary 8.4]{BF}. Assign bidegrees $(1,0),(0,1),(1,1)$ to coordinates of $X$, coordinates of $Y$ and exterior generators respectively. Both the differential and \eqref{eq:LieRes} preserve bidegrees, so Theorem~\ref{thm:LieRes} gives a homology isomorphism in each bidegree. At fixed bidegree all terms are finite-dimensional and only finitely many homological degrees occur, allowing comparison of alternating traces.

On the $K_\g$ side two even coordinates and one odd coordinate of weight $\beta$ together contribute
\[
 \frac{1-qte^\beta}{(1-qe^\beta)(1-te^\beta)}.
\]
Weight zero has multiplicity $\ell$, with the remaining weights all roots. Normalized Haar averaging over a compact form gives the Euler characteristic of invariants. By the Weyl integration formula we multiply by $\prod_{\alpha\in\Phi}(1-e^\alpha)$, take the constant term and divide by $|W|$, giving the left side of \eqref{eq:ct} divided by $|W|$.

On the Cartan side for each $w$ multiply the corresponding factors of its eigenvalues to get the summand on the right of \eqref{eq:ct}. The $W$-modules $\h$ and $\h^*$ are isomorphic. Averaging again gives the Euler characteristic of invariants. The common factors $|W|^{-1}$ cancel.
\end{proof}

\minorhead{Two checks.}
For a torus the root set is empty and both sides reduce to the same $\ell$th power. For a rank-one semisimple algebra $W=\{1,-1\}$ and the right side becomes
\[
 \frac{1-qt}{(1-q)(1-t)}+\frac{1+qt}{(1+q)(1+t)}.
\]
Its constant coefficient is $2$, as is $\CT(1-e^\alpha)(1-e^{-\alpha})$. This checks both the group order factor and the inclusion of negative roots.

\section{Restriction for groups and commutator labels}\label{sec:groupproof}
We now adapt the trace to group commutators over $\C$, written in the order $xyx^{-1}y^{-1}$. Li, Nadler and Yun \cite[Theorem 6.3.1(2) and Corollary 6.3.5]{LNY} identify restriction on classical functions and compute the algebra of derived functions, respectively. The labels below index the summands in their formula. We describe the graded algebra map for each summand by evaluating on a family of pairs and restricting the odd variables.

Let $G$ be a connected complex reductive group with maximal torus $T$, $\g=\Lie G$, $\tlie=\Lie T$ and $W=N_G(T)/T$. Write $e$ for the identity, $c_G(x,y)=xyx^{-1}y^{-1}$ and define
\begin{align*}
 B_i(G)&=\Tor_i^{\C[G]}\big(\C[G^2],\C_e\big)^G,\\
 D_i(T,W)&=\big(\C[T^2]\otimes\bigwedge\nolimits^i\tlie^*\big)^W .
\end{align*}
The two algebra structures in the first line come from $c_G$ and $e$. Since $G$-invariants are exact in characteristic zero, $B_i(G)$ is cohomology in degree $-i$ of functions on the derived commuting stack. On the torus the commutator is constantly $e$ and self-intersection of $e\in T$ contributes $\bigwedge^i\tlie^*$. The torus embedding induces multiplicative restriction
\begin{equation}\label{eq:GroupRes}
 \rho_i:B_i(G)\longrightarrow D_i(T,W).
\end{equation}

\subsection{Labels and restriction maps}
Take the finite central isogeny $\widetilde G=G_{\der}^{\mathrm{sc}}\times Z(G)^\circ\to G$. The commutator of any lifts of a commuting pair gives an element $c\in\ker(G_{\der}^{\mathrm{sc}}\to G_{\der})$ independent of the lifts. This group is finite discrete in characteristic zero, giving a clopen decomposition of the commuting scheme. Indeed the commutator on the central cover is invariant under deck transformations and descends. The $\Tor_i$ are modules over the commuting scheme, so decompose by labels. Write $B_i(G)_c$ for the corresponding summand.
Every $c$ occurs for a semisimple commuting pair. On the simply connected semisimple cover choose a maximal torus and a representative $n$ of a Coxeter element in each simple factor. Since the Coxeter element has no eigenvalue one on the real span of the roots, the torus map $a\mapsto ana^{-1}n^{-1}$ is an isogeny and can take the value $c$. A positive power of $n$ belongs to the torus, guaranteeing semisimplicity.

For a semisimple commuting pair with label $c$, choose a maximal torus $S$ of the common centralizer. Write
\[
 L=Z_G(S),\qquad S=Z(L)^\circ,\qquad
 T_c=L/L_\der,\qquad W_c=N_G(S)/L,\qquad \slie=\Lie S.
\]
The equality $S=Z(L)^\circ$ follows by maximality. Here $L$ is a Levi subgroup and $S\to T_c$ a finite isogeny, whose differential identifies their Lie algebras. Write the pair as an element of $S^2$ times a pair $(x_c,y_c)$ in $L_\der$. The connected lift of $S$ commutes with lifts of elements of $L$ since these commutators take values in a finite central subgroup and are trivial at the identity. Thus the new pair still has label $c$.

\begin{lem}[Parameters of semisimple pairs]\label{lem:labels}
The conjugacy class of $S$ depends only on $c$. Once $S$ is fixed, semisimple commuting pairs of label $c$ in $L_\der$ form one $L_\der$-orbit with finite stabilizer. Every semisimple commuting pair in $G$ with that label is conjugate to
\[
                    (s_1 x_c,s_2 y_c),\qquad s_1,s_2\in S.
\]
\end{lem}
\begin{proof}
This is the semisimple classification used in \cite[Section 6.2, Proposition 6.2.1]{LNY}. Uniqueness is in the derived group, keeping the central parameters separately. We give details of passage from compact to complex groups.

Decompose the two commuting semisimple elements into elliptic and positive real parts in the diagonalizable algebraic group they generate, taking phase and absolute value on each character. Place the compact closure of the elliptic subgroup inside a maximal compact subgroup. The positive parts generate a connected algebraic torus in the complex centralizer of this closure, since a character of finite order on the positive generators takes value one on them. Extend this torus to a maximal torus in the identity component of the centralizer. It is also maximal in the original common centralizer. By conjugacy of maximal tori of a connected reductive group, removing the positive real parts does not change the conjugacy class of the torus. The label is constant under continuous contraction of these parts.

In the compact subgroup lift to simple simply connected factors and the center, retaining the center in full. On each simple factor \cite[Proposition 4.2.1 and Corollary 4.2.2]{BFM} determine the conjugacy class of a maximal torus of the common centralizer and uniqueness of the pair with specified central commutator in the derived group of the torus centralizer. Under a finite central isogeny the same fixed vectors of the adjoint action determine the Lie algebras of these centralizers. Complexifying the identity component of a compact centralizer gives that of the complex centralizer. This proves the first assertion.

A positive-dimensional common torus for a semisimple pair in $L_\der$ of label $c$ would enlarge $S$ contrary to the maximal dimension just proved. Thus its common centralizer is finite, since the pair generates a diagonalizable group with reductive centralizer. The positive parts are trivial by connectedness as above. Conjugate the pair into a maximal compact subgroup of $L_\der$ and lift it to the derived group of the corresponding Levi in $\widetilde G$. This is the derived group of a Levi in the original simply connected semisimple group, hence simply connected. Its covering kernel over $L_\der$ lies in the original central covering kernel, and the commutator of the lifts is still the specified $c$. Compact uniqueness therefore gives uniqueness in $L_\der$. For any original semisimple pair first conjugate the maximal torus and then separate the two central coordinates.
\end{proof}

\begin{thm}[Componentwise group formula]\label{thm:uncondall}
Restriction to $(s_1 x_c,s_2 y_c)$ and restriction of exterior variables to $\slie$ induce, after descent along the finite isogeny, a graded algebra isomorphism
\begin{equation}\label{eq:allgroup}
 B_\bullet(G)_c \xrightarrow{\ \sim\ }
 \left(\C[T_c^2]\otimes\bigwedge\nolimits^\bullet\slie^*\right)^{W_c}.
\end{equation}
\end{thm}
Intrinsically the restriction comes from the commutator square with the family $S^2\to G^2$ above and $S\hookrightarrow G$. For the equivariant coordinates $z$ constructed below, $L$ fixes $S$ pointwise, so $z(S)$ is fixed by $L$ and lies in the center $\slie$ of $\mathfrak l$. Use $z|_S$ as parameters. The commutator on the family is constantly $e$, so a coordinate change acts on exterior generators only through its differential. Thus $d_e z=\id$ gives $\g^*\to\slie^*$ independently of coordinates.
\begin{cor}\label{thm:group}
If $G_\der$ is simply connected, \eqref{eq:GroupRes} is an isomorphism. For any connected complex reductive group it gives an isomorphism on the component admitting commuting lifts.
\end{cor}
\begin{proof}
For $c=1$ take $(x_c,y_c)=(1,1)$ and $S=L=T$.
\end{proof}
Corollary~\ref{thm:group} concerns the natural map of \cite[Section 6.1.1, (6.7)--(6.9) and Conjecture 1]{BRY}, using the Tor description in \cite[(6.4)]{BRY}. For $\mathrm{GL}_n$, the localized equations of \cite[Conjecture 5.3.2]{DA} give the same assertion. Indeed $XYX^{-1}Y^{-1}-1=(XY-YX)X^{-1}Y^{-1}$. Right multiplication by $X^{-1}Y^{-1}$ is an invertible change of equations and induces the corresponding change of exterior generators on the diagonal. Weak equivalences of simplicial commutative algebras are detected by homology after normalization.
For this corollary alone one may replace the semisimple classification by connectedness of semisimple centralizers in a simply connected semisimple group, which puts two commuting semisimple elements in a common maximal torus. The case admitting commuting lifts follows by central isogeny.

\subsection{Coordinates near the identity}

\begin{lem}[Equivariant coordinates]\label{lem:coordinates}
There is a conjugation-equivariant regular map $z:G\to\g$ with $z(e)=0$ and $d_e z=\id$. Its components give regular parameters at $e$ and their Koszul complex freely resolves $\C_e$ on a conjugation-invariant principal open neighborhood of $e$. Moreover $z(T)\subset\tlie$ and more generally $z(S)\subset\Lie Z_G(S)$ for every torus $S\subset G$.
\end{lem}
\begin{proof}
In the maximal ideal $\mathfrak m$ at $e$ choose a finite-dimensional rational $G$-submodule surjecting onto $\mathfrak m/\mathfrak m^2=\g^*$. Take an equivariant section by complete reducibility. Regard the section as $z^*$ to obtain $z$. By equivariance, for $s\in S$ the element $z(s)$ is $S$-fixed. In particular $z(T)\subset\tlie$. By the Jacobian criterion the zero fiber has an isolated reduced point at $e$. The rest is closed and conjugation-invariant. Take a function vanishing there and equal to one at $e$ and apply the Reynolds projection, preserving those values. Call the resulting function $b$. On $D(b)$ only $e$ lies over zero. There the components form regular parameters, while at other points the Koszul complex is exact.
\end{proof}
Hence on $b(c_G)\ne0$ use
\begin{equation}\label{eq:groupK}
 \scrK_G=\left(\OO\otimes\bigwedge\nolimits^\bullet\g^*,\
                         d\xi=\xi(z(c_G))\right)
\end{equation}
to compute Tor. Localization loses no homology since $b(c_G)$ acts on each Tor by $b(e)=1$. With torus coordinates $z|_T$, \eqref{eq:GroupRes} simply restricts functions and exterior variables at chain level.

\begin{lem}[Koszul homology at a smooth zero scheme]\label{lem:clean}
Suppose the scheme $Z$ cut out by functions $f_1,\ldots,f_N$ on a smooth affine variety $V$ is smooth near $p\in Z$. For the corresponding map $f:V\to\C^N$,
\[
 \HH_i(K(f))\otimes_{\OO_Z}\C_p
 \simeq\bigwedge\nolimits^i\ker\bigl((d_pf)^*:(\C^N)^*\to T_p^*V\bigr).
\]
The isomorphism evaluates cycle coefficients at $p$.
\end{lem}
\begin{proof}
In the local ring select $r$ components with independent differentials spanning the conormal space. They generate the ideal by Nakayama and form a regular sequence. The remaining functions are combinations of them. An invertible triangular basis change turns the last $N-r$ functions into zero. The Koszul complex becomes the tensor product of the regular sequence resolution with an exterior algebra with zero differential. On evaluation the former contributes constants and the generators of the latter give a basis of the indicated kernel. The description is independent of the change of basis and respects stabilizers.
\end{proof}

\subsection{Calculation in the Levi subgroup}
Let $P$ be a parabolic with Levi $L$ and unipotent radical $U$. Put $\mathfrak p=\Lie P$ and $\mathfrak l=\Lie L$. A one-parameter subgroup $\lambda$ central in $L$ contracts $U$ to the identity. Conjugation equivariance and passage to the limit give $z(P)\subset\mathfrak p$, $z(L)\subset\mathfrak l$, compatibly with projection $P\to L$. Restrict \eqref{eq:groupK} to $P,L$ and shrink the value spaces accordingly, writing $\scrK_P,\scrK_L$. Work on the principal open $b(c_G)\ne0$. At $e$ we still have regular parameters and there are no other zeros. On $P^2$ the denominator $b(c_G)$ is pulled back from $L^2$.

Fix $c$ and consider the same label on the commuting scheme of $L_\der$, always computed by lifting after inclusion in $G$. The semisimple parts of any commuting pair retain the label. Indeed their unipotent parts commute with one another and both semisimple parts and can be contracted simultaneously to the identity by exponentiation. By Lemma~\ref{lem:labels} the semisimple parts have finite common centralizer in $L_\der$, so both unipotent parts are trivial. This label therefore has just one orbit there.

At any commuting pair $(x,y)$ use tangent curves $(\exp(tV)x,\exp(tW)y)$ to obtain
\begin{equation}\label{eq:diffgp}
 d c_G(V,W)=(1-\Ad_y)V+(\Ad_x-1)W .
\end{equation}
On the orbit in $L_\der$, $\Ad_x,\Ad_y$ are simultaneously diagonalizable with no common fixed vectors on $\Lie L_\der$. Thus the differential is surjective there. The corresponding commuting scheme is smooth with Koszul homology only in degree zero. Pull back along the finite central isogeny $S\times L_\der\to L$. The commutator depends only on the two $L_\der$ inputs. The coordinates $z$ may have central components on the derived group, but an invertible change of parameters at the identity eliminates them. Equivalently by Lemma~\ref{lem:clean}, the kernel on covectors along the orbit identifies with $\slie^*$ by restriction of exterior variables.

Evaluation along $(s_1x_c,s_2y_c)$ therefore gives
\begin{equation}\label{eq:lrestrict}
 \HH_i(\scrK_L)^L_c \simeq \C[T_c^2]\otimes\bigwedge\nolimits^i\slie^* .
\end{equation}
Homology here means that of sections on the affine principal open. On the finite cover, taking $L_\der$-invariants removes the homogeneous orbit, whose stabilizer acts trivially on $\slie$. The deck transformations $(S\cap L_\der)^2$ translate the two $S$ factors and preserve the orbit. Their invariants yield \eqref{eq:lrestrict}. The identification is $N_G(S)$-equivariant since the transformed pair $(x_c,y_c)$ belongs to the same $L_\der$-orbit. Restriction from $G$ therefore lands in the $W_c$-invariants and gives the stated natural restriction.

\section{The trace calculation for groups}\label{sec:gtrace}

Let $Y\subset G^2$ be the principal open $b(c_G)\ne0$ and put $F=G/P$, $m=\dim F$, $a=\dim P$ and $d=\dim G=a+m$. Consider the incidence variety and projection
\[
 X=\{(f,x,y)\in F\times Y:x,y\in P_f\},\quad
 f=gP,\quad P_f=gPg^{-1},\qquad \pi:X\to Y.
\]
Form $\scrK_X$ from $\scrK_P$ by the associated bundle construction over $F$. There is a natural multiplicative restriction
\[
            r:\scrK_G\longrightarrow C=R\pi_*\scrK_X .
\]
On affine $Y$ we identify complexes with their derived global sections.

\begin{lem}\label{lem:groupweight}
Restriction to $L$ identifies $\HH_i(C)^G$ with $\HH_i(\scrK_L)^L$ and takes $r$ to direct restriction to $L$.
\end{lem}
\begin{proof}
For $X=G\times^P(P^2\cap Y)$ apply the homogeneous cochain resolution of Lemma~\ref{lem:traceB} termwise with $(P,L)$ in place of $(B,T)$. As $L$ is linearly reductive, coinduced modules again give direct summands of acyclic sheaves constructed from the group coordinate ring. Taking invariant sections in degree $j$ introduces $\C[U]^{\otimes j}$ followed by $L$-invariants. For $\lambda$ the weights on $\C[P]$ and $\C[U]$ are nonpositive, with zero parts $\C[L]$ and constants respectively. The denominator for localization has weight zero. The weights on $\mathfrak p^*$ are also nonpositive, with zero part $\mathfrak l^*$. Thus the cochain direction reduces to constant cochains, leaving the sections of $\scrK_L^L$ only in degree zero of that direction. Boundedness of Koszul degrees makes each total degree a finite sum. All comparisons are restrictions. In particular each class has a global cycle representative obtained by pulling back an $L$-invariant cycle along $P\to L$.
\end{proof}

\subsection{Definition of the global trace}
On $F$ put $E_f=\Lie P_f$ and $Q=\g/E=T_F$. The regular closed immersion $X\hookrightarrow F\times Y$ has codimension $2m$ and normal bundle two copies of $Q$. Indeed right translation identifies tangent spaces in each group variable with $\g$, and at fixed $f$ quotienting by $E_f$ gives normal coordinates.
The top exterior line on $X$ satisfies
\[
 \det E^*=(\det\g^*\otimes\omega_F)\otimes\det(Q\oplus Q).
\]
Let $i$ denote this immersion. Its codimension and normal bundle give a canonical morphism
\begin{equation}\label{eq:exttop}
 i_*\det E^*\longrightarrow \det\g^*\otimes\omega_F[2m].
\end{equation}
For this use local Ext. Resolve locally by the Koszul complex of a regular sequence. Its dual has only $\operatorname{Ext}^{2m}$, given by the dual top exterior power for the sequence. The determinant from changing generators is compensated by the top exterior power of the normal bundle. Thus the local-to-global Ext spectral sequence gives a global identification in this degree. The identity section of the displayed line bundle identification defines \eqref{eq:exttop}. This construction is equivariant.

Project $\scrK_X$ to $\det E^*[a]$, apply \eqref{eq:exttop} and take the Serre trace in the flag direction to obtain
\[
 \tau:C\longrightarrow \det\g^*[a+2m-m]=\det\g^*[d].
\]
Here $[j]$ places an ordinary sheaf in cohomological degree $-j$. As in Section~\ref{sec:trace} the perfect top exterior pairing of $\scrK_G$ transposes $(v,u)\mapsto \tau(r(v)\,u)$ into $h:C\to\scrK_G$, where $u\in C$, $v\in\scrK_G$. Associativity gives $h(r(v)u)=v h(u)$ and $hr$ is multiplication by $h(1)$. These equalities in the derived category give equalities on homology. Multiplying by the corresponding idempotent on homology selects a fixed label.

\subsection{Contribution of each flag along the semisimple family}
Take $(x,y)=(s_1 x_c,s_2 y_c)$. On a dense open of $S^2$ the map $\Ad_x-1$ on $\g/\mathfrak l$ is invertible. Indeed on each nonzero $S$-weight space each eigenvalue of $\Ad_x$ is a fixed nonzero number times a nonconstant character. The identity component of the common centralizer is then $S$.

On this dense open set exactly $|W_c|$ parabolics of type $P$ contain $x,y$. Indeed if a parabolic contains the diagonalizable group generated by the pair then some Levi contains it, by successive vanishing of first cohomology of a diagonalizable group acting on vector groups in a central series of the unipotent radical. The connected center of that Levi has dimension $\dim S$ and lies in $S$, hence equals $S$. Thus the Levi is $L$. The conjugate parabolics containing this Levi are indexed by $N_G(S)/L$. First conjugate Levis inside the parabolic to make the conjugating element normalize $L$. Then use $N_G(L)=N_G(S)$ and $P\cap N_G(L)=L$, the latter also following from a central cocharacter contracting $U$.

At each such flag use $Q_f$ for the tangent space of $F$ and the normal spaces of both conditions. The differential in the flag direction of the condition $x\in P_f$ is
\[
 V\bmod E_f\ \longmapsto\
 \left.\frac{d}{dt}\right|_{t=0}
      \exp(-tV)x\exp(tV)x^{-1}\bmod E_f
      =(\Ad_x-1)V\bmod E_f .
\]
This is invertible. Eliminating the first condition gives a single local branch. The simple zero trace calculation in Section~\ref{sec:trace}, in normal coordinates defined by right translation, gives $J_f^{-1}$, where $J_f=\det((\Ad_x-1)|_{Q_f})$. The second condition $y\in P_f$ has a local resolution using $m$ normal generators. By \eqref{eq:diffgp} and $d_e z=\id$, the comparison matrix from the commutator equations to the remaining normal directions is $(\Ad_x-1)|_{Q_f}$. Its action on the top exterior power contributes $J_f$, cancelling $J_f^{-1}$.

To verify this in higher homology, on the branch after eliminating the first condition trivialize locally $\g=E\oplus Q$ and write $v$ for equations of the second condition. By right translation identify its conormal bundle along $P_f$ with the constant bundle $Q_f^*$. On an affine neighborhood of $y$ lift a fixed basis from the ideal modulo its square to generators $v_j$ of the ideal. By Nakayama they form a regular sequence after shrinking, compatible with the right translation frame along the entire local intersection. The $Q$ component of $z(c_G)$ vanishes on $v=0$, so equals $A v$, with normal coefficient at the point equal to the invertible matrix above. Use the $E$ component itself as extension to the ambient space. The complex on this branch is thus represented by the Koszul complex for the $E$ component tensored with $K(v)$. The comparison for $r$ acts by $A^*$ on exterior generators of $Q$ and by the identity on those of $E$, giving a local quasi-isomorphism. Top projection multiplies by $\det A$. This agrees with the regular sequence definition of \eqref{eq:exttop}. At the commuting pair the determinants cancel, leaving the same nonzero constant on each branch. Absorb the common ordering sign and trace normalization in $h$, giving coefficient one on every branch.

To check that the local calculation restricts the global trace, fix $x$ and write $F^x$ for the fixed flag scheme. Each $f$ above is an isolated reduced clopen point of $F^x$. Its complement after deleting all these points is a projective scheme $F'$. The projection $\{(f',y'):f'\in F',\,y'\in P_{f'}\}\to G$ has closed image avoiding $y$. Removing that image and restricting to $Y_x$ yields a neighborhood $V$ of $y$. Over $V$ the scheme $X_x$ is the disjoint union of the $\{f\}\times(P_f\cap V)$. The local regular sequences cutting out $X$ remain regular after this base change. Thus both complexes and \eqref{eq:exttop} admit termwise derived base change as in Section~\ref{sec:trace}. On each branch the top Ext class factors under the two sets of equations as the external product of the top classes of the point in $F$ and of $P_f\cap V$ in $V$. Compute integration at the point by the local cutoffs in Lemma~\ref{lem:traceResidue}, without requiring other fixed points to be isolated. In the normal frame for the first condition this point trace is $J_f^{-1}$. In the local ring at $y$, by the pairing of Lemma~\ref{lem:traceBranch} this branch contributes $\delta_f r_f^{-1}$ to $h$, where $r_f$ is restriction to the branch and $\delta_f(y')=\det A(f,y')/J_f$. Since $\delta_f(y)=1$, exact cancellation at the point alone suffices for evaluation of exterior variables in $\slie^*$.

\subsection{From the orbit sum to the whole space}
In the identifications of \eqref{eq:lrestrict} and Lemma~\ref{lem:groupweight} let $f=nP$ correspond to $w\in W_c$. Let $\varepsilon_G,\varepsilon_f$ denote evaluation at the pair followed by restriction of exterior variables to $\slie$ on the two complexes. Since $\slie\subset E_f$, we have $\varepsilon_f r_f=\varepsilon_G$ and hence $\varepsilon_G r_f^{-1}=\varepsilon_f$ on homology. This does not require commutation of fibers and homology. Use a global cycle representative from Lemma~\ref{lem:groupweight}, move the flag to the base point by $n^{-1}$ and project to $L$. The pair $(n^{-1}x_cn,n^{-1}y_cn)$ is conjugate to $(x_c,y_c)$ in $L_\der$, which fixes $\slie$ pointwise. Thus the summand is the value after $w$ acts on both inputs and exterior variables. As $\delta_f(y)=1$, for $u\in\HH_i(C)^G_c$ on the indicated open set we have
\begin{equation}\label{eq:weylsum}
                  r h(u)=\sum_{w\in W_c}w u .
\end{equation}
Pulling back to $S^2$ gives regular functions valued in a fixed vector space. Equality on a dense open implies equality everywhere, hence on $T_c^2$. This proves surjectivity of \eqref{eq:allgroup}.

For injectivity use the unit of the summand of label $c$. Then $h(1)$ has value $|W_c|$ at all semisimple pairs of that label. Every commuting pair has a semisimple pair in its orbit closure. Indeed the unipotent parts generate, after Zariski closure, a connected unipotent subgroup in the identity component of the common centralizer of the semisimple parts. Put it in the unipotent radical of a Borel subgroup of that reductive group and contract by a one-parameter subgroup. The invariant $h(1)$ therefore has this nonzero value at every closed point of the label. Hence it is a unit in the degree-zero ring with automatically invariant inverse, even if that ring has nilpotents. Since $hr$ is multiplication by this unit, restriction is injective. This proves Theorem~\ref{thm:uncondall}.\hfill$\square$

\minorhead{A nontrivial label.}
For $G=\mathrm{PGL}_2$ take a pair with lift commutator $-1$ in $\mathrm{SL}_2$, for instance the anticommuting matrices $\operatorname{diag}(\sqrt{-1},-\sqrt{-1})$ and $\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$. Their common centralizer has zero Lie algebra, so $S=1$, $L=G$. The formula gives $\C$ in degree zero and zero otherwise, also obtained directly from the surjective commutator differential.

\minorhead{Base field for the group statement.} For the groups of \cite[Conjecture 1]{BRY} the split root data and torus embeddings may be taken over $\mathbb Q$. The two-sided bar resolution computing Tor shows termwise that flat extension commutes with homology and the natural map. Invariants commute with it as well. Thus the result applies over the algebraically closed field of characteristic zero in that conjecture.

\section{Homology before conjugation invariants}\label{sec:allhom}
Return to Lie algebras over $\C$, retaining $R,A,\mathcal D,D,r,h$ from Section~\ref{sec:trace}. There $hr=|W|\id_A$ was established before taking $G$-invariants. With Ginzburg's vanishing theorem we can also compute $rh$ on all homology. We relate this computation to the parabolic transfer of \cite[Theorem 3.1]{HLQb}.

\subsection{The statement and the vanishing theorem}
Let $I\subset R=\C[\g^2]$ be the ideal generated by the coordinates of $[x,y]$ and put $C=\Spec(R/I)$. Consider the isospectral commuting variety
\[
 \mathfrak X=\overline{\{(\Ad_g a,\Ad_g b,a,b)
             \mid a,b\in\h,\ a\text{ regular},\ g\in G\}}
       \ \subset\ \g^2\times\h^2
\]
with reduced closure, and write $S$ for the coordinate ring of its normalization. The actions of $G$ on the first two coordinates and $W$ on the last two lift to the normalization. This is the variety of \cite[Sections 1 and 2]{Gin}, also described by a reduced fiber product. Indeed the simultaneous semisimple parts of a commuting pair may be taken in a common Cartan and determine its closed orbit. The last two coordinates in the fiber product are one Weyl labeling of that semisimple pair. By Richardson \cite[Theorem A]{Ric}, the commuting variety is the closure of the pairs conjugate into $\h$. Projection of the displayed closure is finite with closed image containing the dense regular semisimple open set. All labels in each fiber form a single $W$-orbit, so the $W$-stable closure reaches every label.\par\smallskip\noindent\textit{Comparison with parabolic transfer.} Take $P=G$ in \cite[proof of Theorem 3.1, (3.3)]{HLQb}. Step~1 gives the filtration leading to \eqref{eq:hd}. On the regular semisimple locus, Step~3 identifies pullback to each sheet with the identity on the exterior algebra of the dual centralizer bundle. The normalized transfer of Steps~4 and~5 sends the unit of each sheet to $1$. By linearity over the ambient complex, it therefore sums the sheets in every cohomological degree. The Cartan identifications on different sheets differ by the Weyl action, including its action on the exterior factors. This extends the degree-zero averaging formula to all degrees by density, since each exterior degree in \eqref{eq:hd} is free over $S$. We give the corresponding calculation for the integral transfer in \eqref{eq:noninvproj}.

\begin{thm}\label{thm:allhom}
On $\g^2$ there is a $G$-equivariant bigraded algebra isomorphism
\begin{equation}\label{eq:allhom}
 \HH^{-\bullet}(A)\ \xrightarrow{\ \sim\ }\
     \left(S\otimes\bigwedge\nolimits^\bullet\h^*\right)^W .
\end{equation}
The two even coordinates have bidegrees $(1,0),(0,1)$ and the exterior generators have bidegree $(1,1)$. The isomorphism is induced by $r$. Consequently $R/I=S^W$ is a normal domain. Each nonzero homology module is maximal Cohen--Macaulay over $R/I$, of rank $\binom{\dim\h}{i}$ in degree $i$. In particular $I$ is strongly Cohen--Macaulay.
\end{thm}

Put $N=G\times^B\Lie U\subset E$ and $\mathcal K=K(N,[x,y])$ on $X$, still the total space of $E\oplus E$. We use
\begin{equation}\label{eq:gin}
 \HH^j\mathrm R\Gamma(X,\mathcal K)=
 \begin{cases} S&j=0,\\0&j\ne0,\end{cases}
 \qquad S\ \text{is maximal Cohen--Macaulay over}\ S^W .
\end{equation}
An invariant form identifies $N\simeq T^*F$. Thus the homological complex of \cite[Section 3.4]{Gin}, built from exterior powers of $T_F$ and contraction with the bracket section, is $\mathcal K$ after reindexing $i\mapsto-i$. The first assertion and its algebra structure are \cite[Theorem 4.5.2 and Corollary 4.5.3]{Gin}. The identification respects the $\C[\g^2\times\h^2]$-action, with Cartan coordinates from $E\to E/N$. The second assertion and $S^W=\C[C^{\rm norm}]$ follow from \cite[Corollary 1.5.1]{Gin}, taking the normalization of the reduction. At this stage we have yet to prove $R/I\to S^W$ is an isomorphism. For the following filtration in the degree-zero calculation for $\mathfrak{sl}_m$ see also \cite[proof of Corollary 3.2]{HLQ}. For arbitrary connected complex reductive groups the same filtration appears in \cite[proof of Theorem 3.1, Step 1]{HLQb}.

\subsection{The filtration and algebra structure}
From $E/N=\h\otimes\OO_F$ we obtain
\[
 0\longrightarrow\h^*\otimes\OO_F
  \longrightarrow E^*\longrightarrow N^*\longrightarrow0.
\]
The image of $\h^*$ consists of degree $-1$ cycles in $\mathcal D$. Filter $\mathcal D$ decreasingly by powers of the ideal they generate. The $p$th graded quotient is $\mathcal K\otimes\bigwedge^p\h^*[p]$, as one sees by locally splitting the bundles. Exterior multiplication makes this independent of splitting. By \eqref{eq:gin} the derived global sections of this quotient have cohomology only in degree $-p$. Differentials of the filtration spectral sequence raise total degree by one while strictly raising filtration index. Nonzero terms can occur only where total degree equals the negative of filtration index, so all differentials vanish. The filtration is finite with one term in each total degree, giving a canonical algebra isomorphism
\begin{equation}\label{eq:hd}
 \HH^{-\bullet}(D)=S\otimes\bigwedge\nolimits^\bullet\h^* .
\end{equation}
Explicitly $\mathcal D\to\mathcal K$ identifies degree zero with $S$, and negative degrees arise by multiplying these degree-zero classes by the indicated global exterior cycles. This gives the right side a diagonal $W$-action without requiring a lift to $\mathcal D$ itself.

\subsection{Isospectral labels and averaging}
Under \eqref{eq:hd} we claim
\begin{equation}\label{eq:noninvproj}
 \HH^\bullet(rh)=\sum_{w\in W}w .
\end{equation}
Take regular semisimple $x\in\h$ in \eqref{eq:traceInverse} and also take $y\in\h$. At each $p_w=\dot w B$ restrict $y$ to $\h$ and the exterior generators to $\h^*$ and evaluate. This defines an evaluation map on $\HH^{-\bullet}(D)$ with values in $\bigwedge^\bullet\h^*$. For $a\in S$ and $\xi\in\bigwedge\h^*$ the value is
\[
 e_w(a\otimes\xi)
   =a(x,y,w^{-1}x,w^{-1}y)\,w\xi .
\]
Indeed the dual exterior variables from $E/N$ give $w\xi$. The even coordinates arise from the algebra action of \eqref{eq:gin}, with prescribed values at this point. The normalization has only one point over the label. The locus of regular semisimple first coordinate is isomorphic to $G/T\times\h^{\rm rs}\times\h$, sending $gT,a,b$ to $(\Ad_g a,\Ad_g b,a,b)$. The inverse takes the coset transporting $a$ to the first coordinate together with the two Cartan coordinates, as may be checked on each sheet of the finite \'etale cover diagonalizing a regular semisimple element with ordered Cartan label. This open is smooth, hence even coordinate evaluation has a unique algebra extension to $S$.

By \eqref{eq:traceInverse}, for any $z\in\HH^{-\bullet}(D)$,
\[
 e_1\bigl(\HH^\bullet(rh)z\bigr)=
       \sum_w e_w(z)= e_1\left(\sum_w wz\right).
\]
The first equality uses that composing any $r_p$ with restriction to $\h$ gives the same map. The second uses pullback of functions in $S$ and simultaneous action on exterior generators. By $G$-equivariance this tests all isospectral points with regular semisimple first coordinate, without requiring $z$ to be $G$-invariant. The right side of \eqref{eq:hd} is free over the domain $S$. Thus comparison on the dense open proves \eqref{eq:noninvproj}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:allhom}]
Since $hr=|W|\id$, $\HH^\bullet(r)$ is injective with image the stated invariants by \eqref{eq:noninvproj}. In degree zero this is $R/I\to S^W$, proving reducedness and normality of the full commuting scheme. Each homology module is a summand of a finite sum of copies of $S$ by finite group averaging, hence maximal Cohen--Macaulay by \eqref{eq:gin}. The $W$-cover of the regular semisimple open gives the ranks. Strong Cohen--Macaulayness requires the Koszul homology of a minimal generating sequence to be Cohen--Macaulay. In any local ring use invertible column operations to replace redundant generators by zero. The homology of the minimal sequence is then a summand of the original homology, giving the assertion.
\end{proof}

\minorhead{Comparison with earlier results.}
Normality and Cohen--Macaulayness of the classical commuting scheme are also proved by Sempliner and Yang \cite[Theorem 1.2]{SY}, including a range of positive characteristics, and over $\C$ by Hemelsoet, Lachowska and Qi \cite[Theorem 1.5 and Corollary 3.4]{HLQb}. For other approaches to the classical scheme see Charbonnel \cite{Char25}, Sheshmani, Xia and Yuan \cite{SXY} for $\mathfrak{gl}_n$, and Goyal \cite{Goy} for $\mathfrak g_2$. Ginzburg \cite[Theorems 1.5.2(ii) and 1.6.1(iii)]{Gin} identifies the isotypic components for exterior powers over the regular commuting locus and computes the invariant sections there. Formula~\eqref{eq:allhom} describes the product on Koszul homology over the entire scheme. The proof of Theorem~\ref{thm:LieRes} in Sections~\ref{sec:trace} and~\ref{sec:lie} is independent of \eqref{eq:gin}.

\section{Ordinary and symbolic powers and the normal cone}\label{sec:power}
The maximal Cohen--Macaulay property in \eqref{eq:allhom} also controls powers of the commutation ideal. We estimate local numbers of generators and give the required approximation complex argument. Write $\mathcal R(I)=\bigoplus_{k\ge0}I^k t^k$, $\operatorname{gr}_I R=\bigoplus_{k\ge0}I^k/I^{k+1}$ and $I^{(k)}=I^k R_I\cap R$.

\begin{thm}\label{thm:power}
The commutation ideal $I$ satisfies
\[
 \Sym_R I\ \simeq\ \mathcal R(I),\qquad
 \Sym_{R/I}(I/I^2)\ \simeq\ \operatorname{gr}_I R,\qquad
 I^{(k)}=I^k\quad(k\ge1).
\]
The two algebras are normal Cohen--Macaulay domains. Moreover the normal cone has Gorenstein coordinate ring $\operatorname{gr}_I R$.
\end{thm}
The center only introduces two sets of independent polynomial variables, so we may remove it. Equality of symbolic and ordinary powers will follow directly from the associated graded ring being a domain, which is preserved as well. The zero ideal is immediate. Assume $\g$ nonzero semisimple and put $d=\dim\g,\ \ell=\dim\h,\ m=2d,\ c=d-\ell$. By \cite[Theorem A]{Ric} the commuting variety is irreducible. The regular semisimple first input has an $\ell$-dimensional centralizer, so the variety has dimension $d+\ell$. Thus $\operatorname{ht}I=c$.

\subsection{Generators on the singular locus}
At a commuting pair $p=(x,y)$ write $\mu(p)$ for the minimal number of local generators of $I$. On the smooth locus $\mu=c$. We prove
\begin{equation}\label{eq:mu}
 \dim\{p\in C_{\rm sing}\mid\mu(p)\ge j\}\ \le m-j-2 .
\end{equation}
Identify $\g$ with $\g^*$ by a nondegenerate invariant symmetric bilinear form. Each invariant polynomial $P$ gives $\langle\nabla P(x),[x,y]\rangle=0$, and $\langle y,[x,y]\rangle=0$ as well. If their coefficient vectors at $p$ span an $a$-dimensional space we can eliminate $a$ generators locally, so $\mu(p)\le d-a$.

\begin{lem}\label{lem:jets}
Write $x=s+u$ for the Jordan decomposition and put $\mathfrak l=\g_s$ with center $\mathfrak z$, $e=\dim\mathfrak z$. The gradients of invariant polynomials at $x$ span a space containing $\mathfrak z+\C u$.
\end{lem}
\begin{proof}
Conjugate so $s\in\h$. On $\mathfrak l$ centered at $s$ prescribe either the linear polynomial $\langle z,v\rangle$ for $z\in\mathfrak z$ or the quadratic polynomial $\langle v,v\rangle/2$. Both are adjoint invariant on $\mathfrak l$ and their restrictions to $\h$ are fixed by the Weyl stabilizer of $s$. Indeed this stabilizer is generated by reflections in roots vanishing on $s$. In the complexification of the real root space take a generic real linear combination of the real and imaginary parts of $s$. It has the same vanishing roots and stabilizer, reducing to face stabilizers of real Weyl chambers.

For any $L\ge2$ prescribe Taylor polynomials to order $L$ at the finite orbit $Ws$ by translating these data by $W$. The $(L+1)$st powers of the distinct maximal ideals are pairwise comaximal. Realize the data by a polynomial, then average over $W$ preserving all prescribed coefficients. Chevalley restriction gives an invariant polynomial $P$ on $\g$. Each homogeneous part of $P(s+v)$ on $\mathfrak l$ is invariant and determined by restriction to $\h$. Thus it matches the data on $\mathfrak l$ through order $L$. At $s+u$ the gradient lies in $\mathfrak l$ since $s$ centralizes $s+u$ and the form is nondegenerate on $\mathfrak l$.

Choose $L$ sufficiently large. For $u=0$ linear terms suffice. Otherwise take a neutral element $H$ of a Jacobson--Morozov triple in $\mathfrak l$ with $[H,u]=2u$. By equivariance the gradient at $u$ of each homogeneous invariant term of degree $j$ has $\ad_H$-weight $2(j-1)$. Choose $L$ so these weights for all $j>L$ exceed the largest weight on $\mathfrak l$. The higher terms then have zero gradient at $u$, giving the desired gradients $z$ and $u$.
\end{proof}

\begin{proof}[Proof of \eqref{eq:mu}]
Fix the conjugacy type of $\mathfrak l$ and the nilpotent orbit of $u$ therein. There are finitely many choices, by root subsets and finiteness of nilpotent orbits in a complex semisimple Lie algebra. The latter also follows from triples. Integral root values of the neutral element $H$ are bounded by the dimension of the adjoint representation, giving finitely many choices up to conjugation into a Cartan. For fixed $H$, its centralizer has open orbit through the raising element on the weight-two space, since the raising operator maps weight zero onto weight two on every irreducible $\mathfrak{sl}_2$ summand. Thus at most one such orbit occurs.

Write $k=\dim\g_x$, constant in each type. There are at most $e$ semisimple parameters and $d-k$ orbit parameters for $x$, and $k$ parameters for $y\in\g_x$. The total dimension is at most $d+e$. At a singular point neither $x$ nor $y$ is regular. Otherwise the common centralizer has dimension at most $\ell$. The invariant form identifies this centralizer with the annihilator of $[\g,y]+[x,\g]$, the image of the bracket differential. Thus the cokernel is dual to the common centralizer. The Jacobian then has rank at least $c$ and the point is smooth. Hence $k>\ell$ and $e<\ell$ in the cases of interest.

For $u\ne0$ the lemma gives $e+1$ independent coefficient vectors. If $y$ lies outside their span, one additional relation gives $\mu(p)\le d-e-2$. Inside the span, $k>\ell\ge e+1$ reduces the dimension by at least one and $\mu(p)\le d-e-1$.

For $u=0$ we have $\g_x=\mathfrak l$. When $y\in\mathfrak z$ the dimension falls by at least three since the nonzero derived algebra $[\mathfrak l,\mathfrak l]$ has dimension at least three. Use $\mu(p)\le d-e$ here. For $y\notin\mathfrak z$ we get $\mu(p)\le d-e-1$ and $y$ in $\mathfrak l$ avoids the regular open subset of $\g$. That open meets $\mathfrak l$ since it contains the regular semisimple elements of $\h$. Thus the dimension falls by at least one. In each case the sum of the parameter dimension and the generator bound is at most $2d-2$.
\end{proof}

\subsection{Two approximation complexes}
Theorem~\ref{thm:allhom} and \eqref{eq:mu} supply the strong Cohen--Macaulay and local generator hypotheses of Herzog, Simis and Vasconcelos \cite[Theorem 2.6]{HSV}. Their theorem already yields the two symmetric algebra identifications, Cohen--Macaulayness of both algebras and the Gorenstein property of the associated graded ring. We give the argument with approximation complexes to track the codimensions needed for normality. Use homological subscripts throughout this subsection. Take the bracket coordinates $f=(f_1,\dots,f_d)$, with Koszul terms, cycles, boundaries and homology denoted by $K_i,Z_i,B_i,H_i$. Over $P=R[T_1,\ldots,T_d]$, contraction $\delta$ with $T$ anticommutes with the original Koszul differential, giving complexes
\[
 \mathcal Z_i=Z_i\otimes_R P(-i),\qquad
 \mathcal M_i=H_i\otimes_R P(-i),\qquad
 d_{\mathcal Z}=d_{\mathcal M}=\delta .
\]
Shifts count only $T$-degree. Zeroth homology of $\mathcal Z$ is $\Sym_R I$ since $Z_1$ gives all linear relations on $f$. Zeroth homology of $\mathcal M$ is $\Sym_{R/I}(I/I^2)$ since after base change modulo $I$ the Koszul boundaries give zero relations and $I\otimes_R R/I=I/I^2$.

\begin{lem}\label{lem:approx}
Both complexes are exact in positive degrees. Their zeroth homologies are Cohen--Macaulay algebras of pure dimensions $m+1$ and $m$ respectively.
\end{lem}
\begin{proof}
First consider exactness. Outside $I$ transform $f$ locally into $(1,0,\ldots,0)$. Then $\mathcal M=0$ and $\mathcal Z$ becomes the Koszul complex of the remaining $d-1$ independent variables. If any positive homology is nonzero choose a prime $\mathfrak p\supset I$ of minimal height at which this happens after localization over $R$. Write $a=\operatorname{ht}\mathfrak p$ and $v=\mu(I_{\mathfrak p})$. By \eqref{eq:mu} or the smooth case, $v\le a$. Indeed $\mu\ge v$ is closed by the Fitting ideals of $I$. If $\mathfrak p$ is singular, its closure lies in the locus of \eqref{eq:mu} for $j=v$, so $v\le a-2$.
Over $R_{\mathfrak p}$ reduce $f$ to a minimal sequence of length $v$ and $d-v$ zeros. Transforming variables accordingly, each complex is the corresponding shorter one extended by polynomial variables and tensored with their Koszul complex. This also holds for cycles since the exterior factors of zero equations have zero original differential. Taking homology in the extra variables first eliminates these variables and their exterior factors. It thus suffices to prove exactness for the shorter sequence. At each fixed $T$-degree its positive homology has finite length over this local ring.

Retain the notation for the shorter sequence. The $H_i$ vanish for $i>v-c$, and all remaining nonzero terms have depth $a-c$ by Theorem~\ref{thm:allhom}. To see vanishing, make a generic invertible change of generators with the first $c$ forming a regular sequence and compute their Koszul homology first. Such choices are possible successively since the local ring is Cohen--Macaulay with infinite residue field, and at each step positive remaining height permits avoidance of the finitely many associated primes. Thus in each fixed degree of $\mathcal M$ the $i$th term has depth at least $i$.

For $\mathcal Z$ use $Z_0=R_{\mathfrak p}$ and the exact sequences
\[
 0\longrightarrow B_i\longrightarrow Z_i\longrightarrow H_i\longrightarrow0,
 \qquad
 0\longrightarrow Z_{i+1}\longrightarrow K_{i+1}\longrightarrow B_i\longrightarrow0
\]
to obtain inductively
\begin{equation}\label{eq:zdepth}
   \operatorname{depth} Z_i\ \ge\ a-v+1+i\quad(0\le i\le v-1),
   \qquad Z_v=0.
\end{equation}
Indeed put the depth of zero equal to infinity. The depth lemma bounds the depth of $Z_{i+1}$ below by the minimum of $a,\operatorname{depth} Z_i+1,\operatorname{depth} H_i+2$. The last term is at least $a-c+2$ for $i\le v-c$ and infinite otherwise. This proves the induction, with top vanishing because $I\ne0$.

Each fixed degree now gives a finite complex over the local ring with term $i$ of depth at least $i$ and positive homology of finite length. The acyclicity lemma of Peskine and Szpiro \cite[Lemma 1.8]{PS} applies. We recall the argument. If $i>0$ is the highest nonzero homology position, apply the depth lemma down the exact tail to see that the incoming image at position $i$ has depth at least $i+1$. The term modulo this image has depth at least $i$, so contains no nonzero finite length submodule. This contradicts the $i$th homology.

Finally localize at a closed point of the support of zeroth homology in $P$. Its image in $R$ has height $m$. Use the full $d$ generators. For $\mathcal M$ each term has depth at least $m-c+d$ and the length is at most $d-c$. For $\mathcal Z$ the bound \eqref{eq:zdepth} still holds with $a=m,v=d$, so after extension to $P$ the terms have depth at least $m+1+i$. The increase of $d$ comes from the regular sequence of the $T_j$ minus their values at the closed point. Thus the zeroth homologies of $\mathcal M,\mathcal Z$ have depths at least $m,m+1$ respectively.
Off $C$, $\Spec\Sym_R I$ is a line bundle and the other spectrum is empty. Over $C$ both spectra have fibers affine spaces of dimension $\mu(p)$. They form vector bundles of rank $c$ over the smooth locus, and by \eqref{eq:mu} the inverse images of the singular locus have dimension at most $m-2$. Thus total dimensions are at most the respective lower bounds on depth, proving purity of dimension and Cohen--Macaulayness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:power}]
By purity of dimension every component of $\Spec\Sym_R I$ meets the inverse image of the complement of $C$, a smooth irreducible line bundle. For $\Spec\Sym_{R/I}(I/I^2)$ the corresponding dense open is the normal bundle over the smooth locus of $C$, again smooth and irreducible. Neither ring has embedded primes, so both are domains. The canonical surjections onto the Rees and associated graded rings are isomorphisms since they are so on the respective open sets. For the second use that a smooth closed subvariety is locally cut out by a regular sequence, whose associated graded ring is a polynomial ring over the quotient.

In both spectra the closed sets over $C_{\rm sing}$ have codimension at least two. Near the smooth locus of $C$ the associated graded spectrum is smooth. The Rees spectrum is smooth in codimension one as well. Indeed with regular local equations $g_1,\ldots,g_c$ the symmetric algebra has defining equations $g_iT_j-g_jT_i$. Where $T_j\ne0$, the equations $g_i=g_jT_i/T_j$ for $i\ne j$ have independent differentials along $C$. The locus with all $T_j=0$ over $C$ has codimension $c+1\ge2$. Both rings are normal by Serre's criterion.
On the normal bundle $\pi:N\to C_{\rm sm}$ the canonical line is $\pi^*(\omega_{C_{\rm sm}}\otimes\det N^*)$, trivial by adjunction for the smooth embedding in $\g^2$. The canonical module of a normal Cohen--Macaulay domain is reflexive and extends uniquely across codimension at least two. It is therefore free of rank one and the normal cone is Gorenstein.

Finally, if $f\notin I^k$, take $0\le j<k$ with $f\in I^j\setminus I^{j+1}$. For every $a\notin I$ the initial forms of $a$ and $f$ have nonzero product in the associated graded domain. Thus $af\notin I^{j+1}$, proving $I^{(k)}=I^k$.
\end{proof}

\section*{Acknowledgements}

This work was partially supported by the Fundamental and Interdisciplinary Disciplines Breakthrough Plan of the Ministry of Education of China (No.\ JYB2025XDXM118) and the National Natural Science Foundation of China under Grant Nos.\ 92464301 and U25A6023.

The authors acknowledge the use of AI tools for exploratory discussions, language refinement, and assistance with the Lean~4 formalization during the preparation of this work.

\appendix
\section{The formal development}\label{app:lean}

The formalization \cite{HC} uses Lean~4.33.1. The file \path{lake-manifest.json} pins Mathlib and its dependencies. The Lean files are unchanged from commit \texttt{87a1a27f46}. The entry point \path{Main.lean} imports the proofs and reports the axioms of 90 selected declarations. The audit traverses the types and proof terms of all $116{,}528$ project declarations with logical content. Their dependency closure contains $231{,}441$ declarations, including library dependencies. The kernel replay from an empty environment uses only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

For Theorem~\ref{thm:LieRes}, the predicate \path{HC193.Results.SectionOne} includes a characterization of the chain map by its formula. In the nonsplit case the target invariants use the descended Weyl group scheme. For Theorem~\ref{thm:uncondall}, the label and the restriction on exterior generators are part of the statement. The formal proof establishes the comparison needed for the flag integral in this setting and treats semisimple pairs algebraically. It does not require general versions of GAGA or of the classification of compact almost commuting pairs as hypotheses.

The table links each result to its principal declaration, with the namespace \path{HC193} omitted. The file \path{Review/Manuscript.md} links the results, 19 labeled equations and 45 further proof topics to their source locations. Run \texttt{./verify.sh -{}-sources} to check this correspondence. The commands in \path{SCOPE.md} also check the dependency paths and repeat the kernel replay.
\begingroup
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.2}
\par\bigskip
\noindent\hfill%
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{.48\linewidth}>{\raggedright\arraybackslash}p{.39\linewidth}@{}}
\toprule
Result & Lean declaration & Scope\\
\midrule
\ref{thm:LieRes} & \href{https://github.com/intern233/derived-harish-chandra-restriction/blob/87a1a27f46c51a897ffcd30b8f371e35f31b93ac/HC193/Results/TensorConclusion.lean#L18}{\nolinkurl{Results.Internal.section_one}} & Restriction and descent over the base field\\
\ref{thm:traceLie} & \href{https://github.com/intern233/derived-harish-chandra-restriction/blob/87a1a27f46c51a897ffcd30b8f371e35f31b93ac/HC193/Results/ComplexGroup.lean#L77}{\nolinkurl{Results.Internal.traceLieComplex}} & The two trace identities over $\C$\\
\ref{lem:traceB} & \href{https://github.com/intern233/derived-harish-chandra-restriction/blob/87a1a27f46c51a897ffcd30b8f371e35f31b93ac/HC193/ClassMap/FlagForms.lean#L50}{\nolinkurl{ClassMap.flagForms}} & Invariant flag classes and representatives\\
\ref{lem:traceResidue} & \href{https://github.com/intern233/derived-harish-chandra-restriction/blob/87a1a27f46c51a897ffcd30b8f371e35f31b93ac/HC193/ResidueAnalytic/AllSections.lean#L111}{\nolinkurl{CT.AtFlag.Rows.Internal.all_sections}} & Local residue and its normalization\\
\ref{lem:traceBranch} & \href{https://github.com/intern233/derived-harish-chandra-restriction/blob/87a1a27f46c51a897ffcd30b8f371e35f31b93ac/HC193/FlagFiber/LinearBranch.lean#L53}{\nolinkurl{CT.AtFlag.Internal.branch_lemma}} & Determinants and the inverse on each branch\\
\bottomrule
\end{tabular}%
\hfill\null\par
\medskip
\noindent\hfill%
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{.48\linewidth}>{\raggedright\arraybackslash}p{.39\linewidth}@{}}
\toprule
Result & Lean declaration & Scope\\
\midrule
\ref{cor:constant} & \href{https://github.com/intern233/derived-harish-chandra-restriction/blob/87a1a27f46c51a897ffcd30b8f371e35f31b93ac/HC193/FlagProof/ComplexSeries.lean#L41}{\nolinkurl{FlagProof.Trace.Internal.complex_series}} & The root constant term and the Weyl average\\
\ref{lem:labels} & \href{https://github.com/intern233/derived-harish-chandra-restriction/blob/87a1a27f46c51a897ffcd30b8f371e35f31b93ac/HC193/Group/LabelGroup.lean#L40}{\nolinkurl{Group.SCFactors.parameters}} & Semisimple pairs with a fixed label\\
\ref{thm:uncondall} & \href{https://github.com/intern233/derived-harish-chandra-restriction/blob/87a1a27f46c51a897ffcd30b8f371e35f31b93ac/HC193/Shuffle/TraceAll.lean#L29}{\nolinkurl{Shuffle.Internal.restriction_by_trace}} & Restriction on each component as a graded algebra map\\
\ref{thm:group} & \href{https://github.com/intern233/derived-harish-chandra-restriction/blob/87a1a27f46c51a897ffcd30b8f371e35f31b93ac/HC193/Shuffle/StandardTrace.lean#L51}{\nolinkurl{Shuffle.Standard.Internal.derived_by_trace}} & Restriction on the component with commuting lifts\\
\ref{lem:coordinates} & \href{https://github.com/intern233/derived-harish-chandra-restriction/blob/87a1a27f46c51a897ffcd30b8f371e35f31b93ac/HC193/Group/Coordinates.lean#L33}{\nolinkurl{Group.LinearlyReductive.coordinates}} & Equivariant coordinates at the identity\\
\ref{lem:clean} & \href{https://github.com/intern233/derived-harish-chandra-restriction/blob/87a1a27f46c51a897ffcd30b8f371e35f31b93ac/HC193/Group/Clean.lean#L72}{\nolinkurl{Group.Clean.clean}} & Evaluation of cycles at a smooth zero\\
\ref{lem:groupweight} & \href{https://github.com/intern233/derived-harish-chandra-restriction/blob/87a1a27f46c51a897ffcd30b8f371e35f31b93ac/HC193/Homogeneous/Groupweight.lean#L133}{\nolinkurl{Group.AffineExt.Pair.Internal.groupweight}} & Invariant parabolic classes and their representatives\\
\ref{thm:allhom} & \href{https://github.com/intern233/derived-harish-chandra-restriction/blob/87a1a27f46c51a897ffcd30b8f371e35f31b93ac/HC193/Results/AllClasses.lean#L24}{\nolinkurl{Results.Internal.all_classes_complex}} & Bigraded algebra, ranks and depth before invariants\\
\ref{thm:power} & \href{https://github.com/intern233/derived-harish-chandra-restriction/blob/87a1a27f46c51a897ffcd30b8f371e35f31b93ac/HC193/PowerDetails/PowerGeometric.lean#L69}{\nolinkurl{PowerDetails.power_geometric}} & Powers, Rees algebra and normal cone\\
\ref{lem:jets} & \href{https://github.com/intern233/derived-harish-chandra-restriction/blob/87a1a27f46c51a897ffcd30b8f371e35f31b93ac/HC193/Powers/JetTheorem.lean#L70}{\nolinkurl{Powers.Jets.jets}} & Invariant gradients and local generators\\
\ref{lem:approx} & \href{https://github.com/intern233/derived-harish-chandra-restriction/blob/87a1a27f46c51a897ffcd30b8f371e35f31b93ac/HC193/PowerDetails/GeometricPackage.lean#L48}{\nolinkurl{PowerDetails.Geometric.approximation}} & Exactness and depth for both approximation complexes\\
\bottomrule
\end{tabular}%
\hfill\null\par
\medskip
\endgroup

\end{document}